\documentclass[11pt,reqno]{amsart}

\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\usepackage[letterpaper,margin=1.15in,headheight=14pt]{geometry}
\usepackage{amssymb,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{rgb}{0.08,0.22,0.38}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Ivan Reznikov},
 pdfsubject={Preprint, 15 December 2026},
 pdftitle={Simultaneous Omissions and Shortest Representations in an Equation of Erd\H{o}s and Graham}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\N}{\mathbb N}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{w}
\newcommand{\tuz}{Tengely, Ulas and Zygad\l o}
\newcommand{\eg}{Erd\H os and Graham}
\DeclareMathOperator{\ord}{ord}
\allowdisplaybreaks[1]
\title[Simultaneous omissions and shortest representations]
{Simultaneous Omissions and Shortest Representations\\
in an Equation of Erd\H os and Graham}
\author{Ivan Reznikov}
\address{ITMO University, Saint Petersburg, Russia}

\date{15 December 2026}
\subjclass[2020]{Primary 11D61}
\keywords{Diophantine equations, dyadic representations, greedy algorithm,
arithmetic progressions, multiplicative order}

\begin{document}
\begin{abstract}
We study how many indices can be omitted from a representation
\(n2^{-n}=\sum_{i=1}^k a_i2^{-a_i}\).
Here \(n\ge1\), \(k\ge2\) and \(1\le a_1<\cdots<a_k\) are integers.
The number of omitted indices in \((n,a_k]\) is \(s=a_k-n-k\).
For any finite list of positive omission counts, possibly repeated,
every arithmetic progression of lengths contains a subprogression
on which all the counts occur simultaneously at distinct starts \(n\).
For fixed \(s\), every sufficiently long representation is greedy
and uniquely shortest at its start. Every other representation
at that start replaces the last term by a sum of later terms.
We also determine the minimum length of a counterexample to the
proposed bound \(a_k\le2(n+k)\). It is \(177\), and every
counterexample of that length has \(n=18\) and \(a_k=392\).
We give Lean~4 certificates for these results.
\end{abstract}
\maketitle

\section{Introduction}

For \(i\ge1\) put \(\wt(i)=i/2^i\). We study the equation
\begin{equation}\label{eq:eg}
  \wt(n)=\sum_{i=1}^k\wt(a_i),\qquad 1\le a_1<\cdots<a_k,\quad n\ge1,\quad k\ge2
\end{equation}
in integers. Let \(N(k)\) count the tuples \((n,a_1,\ldots,a_k)\).
The initial integer \(n\) varies. Write \(m=a_k\) and let \(C_s(k)\)
count the tuples for which \(m=n+k+s\). Each summand is strictly smaller
than the left side, so monotonicity of \(\wt\) gives \(a_i>n\).
Thus \(s\) counts the indices missing from the interval \((n,m]\).
We use \(\N=\{0,1,\ldots\}\) and natural logarithms
except where the base is displayed.

The problem goes back to Erd\H os \cite{erdos74} and the collection
of \eg\ \cite[p.~63]{eg}. Borwein and Loring \cite{bl} gave the
initial block \(a_i=n+i\) for every \(k\) and studied a greedy algorithm.
The question whether a solution exists for every prescribed \(n\)
lies outside our results. See also \cite{erdos88,yu}.
\tuz\ \cite{tuz}, abbreviated TUZ below, bounded \(n\) at fixed \(k\)
and obtained \(N(k)\ge5\) along a progression. Their Conjecture~3.3
asserts \(\limsup_{k\to\infty}N(k)=\infty\).

Cinna Davis's public note of 28 November 2026 \cite{scnov} proves
Conjecture~3.3. It omits a single index in each representation.
Its induction can start in any progression. The 12 December extension
in the same repository \cite[Sections~1--2]{scdec} classifies all such
omissions. For any fixed step \(b\), it gives a subprogression of
modulus at most \(\exp(O_b(t^2\log(2t)))\) on which \(C_1(k)\ge t\)
eventually. Thus even a positive lower relative density for this event in
every progression follows from that work. The accompanying review
credits the December extension to OpenAI Codex and identifies an
earlier counterexample to the proposed endpoint bound in TUZ's own
data. We use both notes as public prior work.

What changes if we prescribe the number of missing indices separately
for each representation? For example, can two representations with
one omission and a third with five omissions occur at a common length
in a specified residue class? The next theorem permits any such list.

A greedy solution here starts at \(n\ge2\), scans \(j=n+1,n+2,\ldots\)
and takes \(\wt(j)\) whenever it does not exceed the current remainder.
This agrees with the strict initialization on p.~455 of \cite{tuz}.
We follow the range \(n\ge2\) of their Theorem~3.5 when referring
to the greedy scan. The equation itself also allows \(n=1\).
In that case \(\wt(1)=\wt(2)\), and strict initialization would start
the scan at \(3\) for either input.

\begin{theorem}[Simultaneous omissions]\label{th:sim}
Let \(s_1,\ldots,s_t\) be any positive integers, with repetitions
allowed. Every progression \(a+b\N\), \(a\ge0,\ b\ge1\), contains a
progression of integers \(k\ge2\) on which there exist \(t\) solutions
of \eqref{eq:eg} with pairwise distinct \(n_i\) and respective final
indices \(n_i+k+s_i\). All \(t\) solutions can be taken to be greedy.
\end{theorem}

The starting integers may depend on \(k\). The proof fixes the distances
of the omissions from each endpoint before imposing the size constraints.
The key step is to insert an omission into a pattern that already
contains omissions. This makes it possible to prescribe counts greater
than one. Prescribing the distances themselves need not work.

\begin{corollary}\label{cor:33}
In every progression and for any \(s,t\ge1\), the set of \(k\)
with \(C_s(k)\ge t\) has positive lower relative density. In particular
\(\limsup N(k)=\infty\). The implication in TUZ Question~3.4 holds.
\end{corollary}
\begin{proof}
Take all \(s_i=s\) in Theorem~\ref{th:sim}. A subprogression
\(a+b(c+d\N)\) with \(d>0\) occupies a proportion tending to
\(1/d\) among the members of \(a+b\N\) up to \(X\) as
\(X\to\infty\). Letting \(t\) increase gives the assertion about
\(N(k)\). This proves the consequent of Question~3.4 independently
of its antecedent, TUZ Conjecture~3.2. The implication already
follows from \cite{scnov}.
\end{proof}

In Theorem~\ref{th:sim} one can require each representation to be
the \emph{unique shortest} at its own start. The reason is a uniform
statement about all patterns, even when their distances change with
\(k\). For each \(s\ge0\) there is a threshold \(K(s)\) such that,
if \(k\ge K(s)\), every solution in this class is greedy. Every
different solution at the same \(n\), of any length, agrees through
the first \(k-1\) terms and replaces \(\wt(m)\) by a sum of later
terms. Theorem~\ref{th:rigid} bounds the exceptions to greediness.
Taking the maximum of the finitely many thresholds and discarding
an initial segment gives the stated strengthening.

Section~\ref{sec:size} treats representations with many omissions.
A violation of \(m\le2(n+k)\) requires \(s>n+k\). The least
violating endpoint \(392\) was already reported in \cite{sclast}.
To minimize the length over \emph{all} endpoints we prove a cutoff
and certify an exhaustive calculation. Theorem~\ref{th:least}
gives the minimum \(k=177\) and determines the start and endpoint
at this length. Section~\ref{sec:verify} identifies the formal results.

We compare the results with the open 11 December version of
Yu's work \cite{yu5}. Two later versions of the same work, both
dated 12 December, have restricted files \cite{restricted}.
We make no claim of priority relative to those versions.

The companion preprint \cite{distribution} studies the distribution
of \(C_1(k)\) and fluctuations of its summatory function.
The present proofs are independent of that study.

\section{Encoding a solution by its omitted indices}\label{sec:mask}

The finite tail identity
\begin{equation}\label{eq:tel}
 \sum_{j=1}^L (n+j)2^{-j}=n+2-(n+L+2)2^{-L}
\end{equation}
follows by differencing \((n+j+2)2^{-j}\) at successive integers.
Since \(a_i\ge n+i\), taking \(L=k\) in \eqref{eq:tel} gives
\(n+k+2\le2^{k+1}\) as in \cite[Theorem~2.1]{tuz}. Equality
forces \(a_i=n+i\) for all \(i\), since the weights are strictly
decreasing from index \(2\) onwards. Conversely this block gives the
unique solution with no omissions
\begin{equation}\label{eq:consec}
 n=2^{k+1}-k-2,\qquad m=2^{k+1}-2.
\end{equation}
In particular \(C_0(k)=1\). There are finitely many solutions at fixed
\(k\). Indeed \(n\) is bounded, and for a positive remaining sum \(z\)
with \(l\) terms still to choose, the next weight must be at least
\(z/l\). Only finitely many indices qualify.

For \(L=k+s\), measure each omission backwards from \(m=n+L\).
Thus the omitted indices are \(m-r\) for
\(r\in R\subseteq\{1,\ldots,L-1\}\), with \(|R|=s\). Define
\[
  D_R=1+\sum_{r\in R}2^r,\qquad S_R=\sum_{r\in R}r2^r.
\]
The constant term in \(D_R\) makes it odd. This encoding extends the
one-omission calculation of \cite{scnov}. It also follows from
the return equation (1) of \cite{scshort} with \(q=1\), \(c=b=2\),
\(K=n\), \(t=L\) and \(N=D_R\).

\begin{proposition}[Exact enumeration]\label{prop:count}
For \(k\ge2,\ s\ge0\), \(C_s(k)\) equals the number of these sets \(R\)
satisfying
\begin{equation}\label{eq:compat}
  2^{k+s+1}+S_R\equiv 2\pmod{D_R}.
\end{equation}
Each such set gives exactly one solution, determined by
\begin{equation}\label{eq:mask}
  D_Rm+2=2^{k+s+1}+S_R,\qquad n=m-k-s.
\end{equation}
\end{proposition}
\begin{proof}
Multiply \eqref{eq:eg} by \(2^m\) and use \eqref{eq:tel} with the
omitted terms subtracted. The resulting equality is
\begin{equation}\label{eq:missing}
  m+2+\sum_{r\in R}(m-r)2^r=2^{L+1},
\end{equation}
which rearranges to \eqref{eq:mask}. All steps are reversible.
At \(m=L\), the left side of \eqref{eq:missing} is strictly below
\(2^{L+1}\). In fact the difference is the sum of
\(j2^{L-j}\) over the retained offsets, including \(L\).
The left side is strictly increasing in \(m\), so the unique real
root has \(m>L\). Condition \eqref{eq:compat} makes it integral.
Exactly \(L-s=k\) offsets remain and include the last one.
Sorting recovers the tuple, which in turn specifies \(R\).
\end{proof}

For a fixed nonempty \(R\), all allowed \(k\) form at most one class
modulo the multiplicative order \(\ord_{D_R}(2)\), subject only to \(k\ge2\) and \(k+s>\max R\).
For each prime power \(p^\nu\Vert D_R\), check whether \(2-S_R\)
belongs to the subgroup generated by \(2\) modulo \(p^\nu\).
If any check fails, no solution exists. Otherwise the discrete logarithms
to base \(2\) determine residues modulo the local orders. They must agree pairwise modulo
the gcd of the corresponding orders. This condition is also sufficient
by the Chinese remainder theorem, applied to \(k+s+1\).

\section{Simultaneous construction}\label{sec:construction}

\begin{lemma}\label{lem:insert}
Fix \(s\ge1\) and a progression of \(k\). For any \(B>0\) there is a
set \(R\) of \(s\) distinct positive integers with \(D_R>B\) and a
subprogression on which \eqref{eq:compat} holds.
\end{lemma}
\begin{proof}
Keep \(e=k+s+1\) throughout, even for sets with fewer than \(s\)
elements. The empty set works on the whole progression. Suppose the
current set works for \(k\in c+d\N\), \(d>0\). At a sufficiently large
\(k_0\) in this progression, put
\[
  e_0=k_0+s+1,\qquad r=\frac{2^{e_0}+S_R-2}{D_R}.
\]
This is an integer. It tends to infinity along the progression, so it
can exceed both \(B\) and every element of \(R\). For
\(R'=R\cup\{r\}\) we have
\[
  2^{e_0}+S_{R'}-2
       =rD_R+r2^r=rD_{R'}.
\]
Since \(D_{R'}\) is odd, Euler's theorem preserves the congruence
on \(k_0+d\varphi(D_{R'})\N\). This is a subprogression of the
previous one. Repeat until there are \(s\) elements. At an insertion
the new position can be much larger than \(k_0+s\). Its only role
at this stage is to satisfy the congruence.
\end{proof}

\begin{lemma}\label{lem:greedy}
For a fixed set \(R\) as in Lemma~\ref{lem:insert}, all sufficiently
large \(k\) on the resulting progression give greedy solutions.
\end{lemma}
\begin{proof}
Eventually \(k+s>\max R\), so Proposition~\ref{prop:count} applies.
Equation~\eqref{eq:mask} gives \(n\to\infty\). At a retained position
the remaining sum includes its weight. At an omitted position \(j=m-r\)
the entire interval after it weighs
\[
 \sum_{i=j+1}^{m}\wt(i)
    =2^{-j}\bigl(j+2-(m+2)2^{-r}\bigr)<\wt(j)
\]
once \(m+2>2^{r+1}\). This holds simultaneously for all the finitely
many \(r\in R\). Induction over the scan shows that it takes exactly
the retained positions and stops at \(m\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sim}]
Apply Lemma~\ref{lem:insert} once for each \(s_i\), always starting
from the last subprogression obtained. On the common progression,
\begin{equation}\label{eq:slopes}
 n_i=\frac{2^{s_i+1}}{D_{R_i}}2^k-k-s_i+
                    \frac{S_{R_i}-2}{D_{R_i}}.
\end{equation}
At each step choose \(B\) large enough to make the new coefficient
of \(2^k\) strictly smaller than every preceding one. This works even
when the same \(s_i\) is repeated. Thus the \(n_i\) are distinct for
all sufficiently large \(k\). Delete a finite initial segment to meet
all cutoffs, including those in Lemma~\ref{lem:greedy}. The remaining
progression still has positive step.
\end{proof}

For a mixed example take \(k=20\). Equation~\eqref{eq:mask} gives
\[
\begin{array}{c|rr|rr}
 R&D_R&S_R&n&m\\ \hline
 \{2\}&5&8&838841&838862\\
 \{3,6\}&73&408&114896&114918
\end{array}
\]
Both patterns work for every \(k=20+36v\), \(v\in\N\), since
\(2^4\equiv1\bmod5\) and \(2^9\equiv1\bmod73\).
The endpoints only increase and already satisfy the strict greedy
test at \(20\). The starts stay distinct by \eqref{eq:slopes}.
One may also append \(s=0\) once, by \eqref{eq:consec} and uniqueness
at the largest possible \(n\).

\section{Few omissions force greedy selection}\label{sec:rigid}

The construction in Section~\ref{sec:construction} keeps each set of
reverse positions fixed along a progression. Here we permit the
positions to vary freely. We use \emph{nongreedy} for the complement
of our definition of a greedy solution, so it includes \(n=1\).

\begin{theorem}\label{th:rigid}
Put \(L=m-n=k+s\) and \(P=\lfloor(s+1)^2/4\rfloor\).
Every nongreedy solution satisfies
\begin{equation}\label{eq:cutoff}
 2^{L+1}\le\bigl(2(L+3)^P+L+10\bigr)^{s+1}.
\end{equation}
In particular there are only finitely many nongreedy solutions for
each fixed \(s\). For all sufficiently large \(k\) at that \(s\),
every other solution at the same \(n\), of any length, is obtained
by replacing the last term by a solution starting at \(m\).
\end{theorem}

Branching between two representations is studied by Borwein and
Loring \cite[Algorithm~3 and Proposition~4]{bl}.
For the initial block \(s=0\) with \(k\ge7\), Yu
\cite[proof of Theorem~1]{yu} obtains the final-term replacement
conclusion and a lower bound for the span of a competing support.
The parameter in that theorem is \(u=k+1\ge8\). Yu's local digit rule
\cite[Lemma~3]{yu5} also describes the two choices at a branch.
The elimination below is related to \cite[Appendix~A, Theorem~7]{yu5},
which considers two successive transitions between possible branches.
Our estimate depends on the number of nonzero binary digits of \(D_R\).
It allows their positions to be arbitrarily far apart.

\begin{lemma}\label{lem:sparse}
Let \(0=e_1\le\cdots\le e_l\) be integers, \(l\ge1\), and
\(1\le c_i\le D\) integers. If \(2^v\mid\sum_i c_i2^{e_i}\) for
\(v\in\N\), then \(2^v\le(D+1)^l\).
\end{lemma}
\begin{proof}
Suppose \(v>0\). Discard exponents at least \(v\).
For each remaining \(i>1\), the preceding partial sum is positive
and divisible by \(2^{e_i}\), since both the total and all terms
from \(i\) onwards are divisible by this power. Adding \(c_i2^{e_i}\) therefore
increases it by a factor at most \(1+c_i\).
The retained sum is at least \(2^v\) and at most
\(c_1\prod_{i=2}^{l}(1+c_i)\le(D+1)^l\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rigid}]
Let \(I\) be the missing absolute indices in \((n,m]\).
Equation~\eqref{eq:missing} and Lemma~\ref{lem:sparse} give
\begin{equation}\label{eq:span}
  2^{L+1}=m+2+\sum_{i\in I} i2^{m-i}\le(m+3)^{s+1}.
\end{equation}
When \(n<8\), we have \(m+3\le L+10\), proving \eqref{eq:cutoff}. Assume \(n\ge8\).
Every selected index fits when scanned with the preceding choices.
Thus a nongreedy solution skips some \(j\in I\) which fits.
The scaled mass of the selected indices after \(j\),
\[
  x_j=2^j\left(\wt(n)-\sum_{a_i<j}\wt(a_i)\right),
\]
is an integer between \(j\) and \(j+2\), with strict upper inequality
by the infinite tail. Set \(\delta=j+2-x_j\in\{1,2\}\),
\(h=j-n+1\), \(t=m-j\). Define two sets, both containing zero,
\[
 A=\{j-i:i\in I,\ i\le j\},\qquad
 B=\{m-i:i\in I,\ i>j\}\cup\{0\}.
\]
The two parts of \eqref{eq:span} take the form
\begin{equation}\label{eq:parts}
 \sum_{a\in A}\alpha_a2^a=2^h,\qquad
 \sum_{b\in B}\gamma_b2^b=\delta\,2^t,
\end{equation}
where
\(\alpha_a=j-a+\delta\ind_{a=0}\) and
\(\gamma_b=m-b+2\ind_{b=0}\).
Indeed the missing mass after \(j\), including the infinite tail
beyond \(m\), is \(\delta 2^{-j}\). Subtracting it from the total
missing mass gives the first identity.

Now \(2^{t-b}\delta\ge\gamma_b>n\ge8\), hence \(t-b\ge3\).
Thus \(\gamma_b\ge j+3\) and \(\alpha_a\le j+2\).
In particular \(1\le\gamma_b-\alpha_a\le L+2\) for every pair.
Put \(E=\sum_{a\in A}2^a,\ F=\sum_{b\in B}2^b\). Cross-multiplication
eliminates \(j\) and gives
\begin{equation}\label{eq:cross}
 \delta 2^t E-2^hF=
 W:=\sum_{a\in A,\ b\in B}(\gamma_b-\alpha_a)2^{a+b}.
\end{equation}
The sum has a term at exponent zero and
\(|A||B|\le P\) terms in all, since \(|A|+|B|=s+1\).
It is divisible by \(2^H\), \(H=\min(h,t)\). Since the sums
in \eqref{eq:parts} both exceed \(n\), we obtain
\[
  n+1\le2^{H+1}\le 2(L+3)^P
\]
by \eqref{eq:parts} and Lemma~\ref{lem:sparse}. Combining with
\eqref{eq:span} proves \eqref{eq:cutoff}. At fixed \(s\) the right
side is a polynomial in \(L\). Only finitely many \(L\), hence
finitely many solutions, are possible.

For the last assertion, \eqref{eq:span} gives
\(n\ge2^{(L+1)/(s+1)}-L-3\), which tends to infinity as \(k\to\infty\)
with \(s\) fixed. Compare the resulting greedy
solution with a different solution at \(n\). At the first disagreement
\(j\) the greedy solution takes \(j\), since a term that does not
fit cannot be selected by either solution. As above, the scaled
remainder just before the decision is \(j\) or \(j+1\). In the
latter case the greedy solution must represent a scaled remainder
of one after \(j\). It must skip all of
\(j+1,\ldots,j+\lfloor\log_2 j\rfloor\), since
\((j+d)2^{-d}>1\) in this range. Since the remainder is positive, the solution must continue
beyond that run. Eventually the run length exceeds \(s\).
Thus the remainder is \(j\) and \(j=m\). The other solution replaces
\(\wt(m)\) by a sum of strictly later weights. It has at least two
such terms by strict decrease. Conversely any such replacement works.
\end{proof}

\begin{corollary}\label{cor:sparse}
For every fixed \(s\), all sufficiently long solutions in this
class are uniquely shortest at their respective \(n\). In particular
\(C_s(k)\) eventually counts precisely the \(n\ge2\) whose greedy
scan ends in \(k\) terms at \(n+k+s\).
\end{corollary}

One can also make Corollary~\ref{cor:33} uniform over intervals.
For fixed \(a,b,s,t\) as there, some integer \(D>0\) works for all
\(L,W\in\N\). At least \(\lfloor W/D\rfloor\) indices
\(L\le i<L+W\) give \(k=a+bi\ge2\) with \(C_s(k)\ge t\) and
the replacement conclusion for all these solutions. Indeed restrict
the prescribed subprogression to large \(k\). If its indices are
\(c+du\), every interval of \(c+d\) consecutive indices meets it.
Take \(D=c+d\) and use disjoint intervals.

\subsection{Quantitative bounds}
The preceding cutoff implies \(s\gg(k/\log k)^{1/3}\) for a
nongreedy solution. We record a refinement using only the terms
of \eqref{eq:cross} visible modulo \(2^H\).

\begin{proposition}\label{prop:quantgreedy}
Along nongreedy solutions with \(k\to\infty\),
\[
 s\ge\left((81/2)^{1/3}-o(1)\right)(k/\log_2 k)^{1/3}.
\]
\end{proposition}
\begin{proof}
It suffices to treat sequences with \(s=O((k/\log k)^{1/3})\).
Then \(L\sim k\), \(s\to\infty\), and \eqref{eq:span} forces
\(n\to\infty\). Use the proof of Theorem~\ref{th:rigid}.
From \(\delta 2^t E=2^h F+W\), Lemma~\ref{lem:sparse} gives
\[
 t\le(|A|+1)|B|\log_2(L+3)=O(s^2\log L)=o(L).
\]
As \(t+h=L+1\), we have \(H=t\) for large \(k\).
Write \(\rho=|A\cap[0,H)|,\ \sigma=|B\cap[0,H)|\), and
\(z=s+1-\rho-\sigma\). Remove from \(W\) all terms with \(a+b\ge H\).
The remaining sum is divisible by \(2^H\). It has at most
\(\rho\sigma\) terms, with coefficients at most \(2t+2\).
Consequently
\begin{equation}\label{eq:active}
 H\le\rho\sigma\log_2(2t+3)
 \le(2/3+o(1))\rho\sigma\log_2 k .
\end{equation}

Each gap between successive members of \(\{n,m\}\cup I\) is at most
\(G=\log_2(2(m+2))\). In fact if the gap ends at \(i\), the sum
of the terms of \eqref{eq:span} belonging to \(i\) and later
positions, divided by \(2^{m-i}\), is a positive multiple of
\(2^{\mathrm{gap}}\). It is less than \(2(m+2)\) by the geometric
series. Also \(G\le H+\log_2(2(L+4))\) since \(n+1\le2^{H+1}\).

The first omission with \(j-i<H\) and \(i\le j\)
is reached from \(n\) in at most \(z+1\) gaps. It lies within
\(H\) of \(j\), and \(m-j=H\). Thus
\[
 L\le 2H+(z+1)G
    \le(z+3)H+(z+1)\log_2(2(L+4)).
\]
By the arithmetic--geometric mean inequality
\((z+3)\rho\sigma\le(s+4)^3/27\). Substituting
\eqref{eq:active} gives \(k\le(2/81+o(1))s^3\log_2 k\).
\end{proof}

It follows that the final-term replacement conclusion also holds
uniformly when \(s\le((81/2)^{1/3}-\eps)(k/\log_2 k)^{1/3}\)
for any fixed \(\eps>0\) and sufficiently large \(k\). Indeed
\eqref{eq:span} gives \(\log_2 n\gg k/(s+1)\), so the forced run
in the proof of Theorem~\ref{th:rigid} is longer than \(s\).

There is a larger range in which the starting integers are distinct
at the same length, without an assumption about greedy selection.

\begin{proposition}\label{prop:distinct}
For all sufficiently large \(k\), no two distinct solutions of length
\(k\) with \(s\le2\sqrt{k}-2\) have the same \(n\), even if their
omission counts differ.
\end{proposition}
\begin{proof}
Suppose two such solutions first differ at \(j\). Consider the one
that takes \(j\), and use \(m,L,s,I\) for this solution. The scaled
remainder before \(j\) is \(j\) or \(j+1\) by the infinite tail bound
for the solution that skips \(j\). The first case is impossible,
since replacing the last term increases the length. In the second
case \(j+1,\ldots,j+r\) are missing, \(r=\lfloor\log_2 j\rfloor\).

Let \(d_i\) be \(2^i\) times the total weight missing strictly
after \(i\), including the infinite tail after \(m\). Then
\(d_n=2,\ d_m=m+2\) and \(d_i=2d_{i-1}-i\ind_{i\in I}\).
These numbers are positive integers. Multiplying the recurrences gives
\[
  2^{L+1}=(m+2)\prod_{i\in I}(1+i/d_i).
\]
The product over the forced run is \(2^r d_j/d_{j+r}\), where
\(d_j=j+1,\ d_{j+r}=j+r+2-2^r\ge r+2\). Thus
\[
 2^{L+1}\le(m+2)^{s-r+1}\frac{2^r(j+1)}{r+2}.
\]
Using \(j+1\le2^{r+1}\) and \(m+2\le2^{r+1}+L\), we get
\[
 k\le r(s-r+2)+1-\log_2(r+2)
       +(s-r+1)\log_2(1+L/2^{r+1}).
\]
But \eqref{eq:span} gives \(\log_2(m+3)\gg\sqrt k\), so
\(j>m-L\) implies \(r\gg\sqrt k\). The last summand is \(o(1)\).
Thus \(k<r(s-r+2)\le(s+2)^2/4\le k\), a contradiction.
\end{proof}

\section{The largest index}\label{sec:size}

\subsection{The linear bound}
TUZ Conjecture~3.7 asserts \(n+k\le m\le2(n+k)\) for every solution.
The lower bound follows from \(a_i\ge n+i\). The upper bound fails.
There is already a short deduction from \cite[p.~456]{tuz}, as observed
in the review accompanying \cite{scdec}. Start with \(\wt(8)\).
Replace the last term successively by the next representation from
the proof of their Corollary~3.6. The endpoints are
\(32,46,392,12230,155942\). Each replacement introduces indices
strictly above the removed index, so there are
\(13+9+169+5919+71826-4=77932\) terms, and
\(155942>2(8+77932)\). Even the first three replacements suffice
if one first writes \(\wt(3)=\wt(4)+\wt(6)+\wt(8)\).
This gives \(191\) terms ending at \(392>388\).
The table in \cite[pp.~393--394]{bl} also contains data implying
a violation, by adding the term at \(15\) in their identity (5.1)
to the 180-term expansion in row \(15\). The result is
\(n=14\), \(k=181\) and \(m=392>390\).

In that table the termination index is one past the largest term.
Even the parameters of the next two witnesses can be recovered by
changing the prefix. For the start \(14\), the doubled remainder
through step \(78\) never equals \(j\) or \(j+1\), so the finite
tail bound forces every choice up to that step. Iterating
\(x_{14}=14,\ x_j=2x_{j-1}-j\ind_{\{2x_{j-1}\ge j\}}\)
gives \(33\) terms and \(x_{78}=40\). The prefixes below reach
the same state with \(37\) and \(29\) terms. Appending the
\(181-33\) terms of the old tail gives the stated lengths.
Here are two explicit witnesses with a common tail.

\begin{proposition}\label{prop:bad}
Equation~\eqref{eq:eg} has solutions with
\((n,k,m)=(3,185,392)\) and \((18,177,392)\).
\end{proposition}
\begin{proof}
Take the respective prefixes
\[
\begin{aligned}
 A_3&=(4,6,9,10,12,14,18,19,21,22,24,26,29,30),\\
 A_{18}&=(19,20,21,23,26,27).
\end{aligned}
\]
For both, \(n2^{32-n}-\sum_{i\in A_n}i2^{32-i}=32\).
Start with \(x_{32}=32\). For \(33\le j\le392\) set
\[
 b_j=\ind_{\{2x_{j-1}\ge j,\ j\notin\{46,79\}\}},\qquad
 x_j=2x_{j-1}-b_jj.
\]
Append precisely the \(j\) with \(b_j=1\), in order.
The following checkpoints give \(x_j\) and the cumulative number
\(c_j=\sum_{i=33}^j b_i\), in blocks of twenty steps.
\[
\begin{array}{c|rrrrrrrrr}
 j&52&72&92&112&132&152&172&192&212\\
 x_j&28&10&68&8&20&66&116&56&114\\
 c_j&13&22&31&41&50&60&69&80&90\\ \hline
 j&232&252&272&292&312&332&352&372&392\\
 x_j&88&194&136&42&152&308&24&202&0\\
 c_j&97&103&113&125&132&142&154&164&171
\end{array}
\]
Thus \(x_{392}=0\) and \(b_{392}=1\). Dividing the recurrence by
\(2^j\) and telescoping gives \eqref{eq:eg}. Both lists are strictly
increasing and have lengths \(14+171=185\) and \(6+171=177\).
The proposed bounds are \(376\) and \(390\).
\end{proof}

The greedy solutions at \(3\) and \(18\) stop at \(8\) and \(32\),
respectively. Whether the bound holds for every greedy solution remains open.

\subsection{A product estimate and the extremum at fixed length}

The fixed-length extremum is due to the December note
\cite[Section~3]{scdec}. For \(k\ge4\) it also gives the stronger
nonconsecutive bound \(m\le(2^{k+2}+6)/5\), attained exactly for
\(4\mid k\) by omitting \(m-2\). We include an alternative proof of
the unrestricted extremum because its product estimate supplies
the cutoff for the least violating length.
For related suffix products and the divisibility at the last
step see \cite[Theorems~2.1(ii), 2.3 and Corollary~2.4]{tuz}.

\begin{lemma}\label{lem:gap}
If \(m>n+k\), then \(n+k\le2^k\).
\end{lemma}
\begin{proof}
Write \(s=m-n-k\). If the first \(k-1\) offsets were \(1,\ldots,k-1\),
\eqref{eq:tel} and the final term would give
\[
 (2^{s+1}-1)(n+k+1)=2^{k+s+1}+s-1 .
\]
Reducing modulo \(2^{s+1}-1\), the right side is congruent to
\(2^j+s-1\) with \(j=k\bmod(s+1)\). This lies strictly between
zero and the modulus since \(s\ge1\) and \(s<2^s\).
Thus some offset \(i\le k-1\) is missing.
By \eqref{eq:missing},
\((n+i)2^{L-i}<2^{L+1}\), giving
\(n+k\le2^{i+1}+k-i-1\le2^k\).
\end{proof}

\begin{lemma}\label{lem:product}
Every solution with \(m\ge4\) satisfies
\(n2^{m-n}\le m(m-1)^{k-1}\).
\end{lemma}
\begin{proof}
Put \(a_0=n\) and
\(y_i=2^{a_i}(\wt(n)-\sum_{j=1}^i\wt(a_j))\) for \(0\le i\le k\).
These are integers, positive for \(i<k\), with \(y_0=n,\ y_k=0\).
For \(1\le i<k\),
\[
 2^{a_i-a_{i-1}} y_{i-1}=a_i+y_i\le(m-1)y_i.
\]
For \(a_i\le m-2\) this uses \(y_i\ge1\).
If \(a_i=m-1\), then \(2y_i=m\) and \(y_i\ge2\), which also suffices.
At the last step \(2^{m-a_{k-1}}y_{k-1}=m\).
Multiplication and cancellation give the result.
\end{proof}

\begin{theorem}[Fixed-length extremum, cf. \cite{scdec}]\label{th:sharp}
For every \(k\ge2\), \(m\le M=2^{k+1}-2\), with equality exactly
for the initial block \eqref{eq:consec}. In particular the separate consequence
\(m\le4(2^k-1)\) printed in TUZ Conjecture~3.7 is true.
\end{theorem}
\begin{proof}
Assume \(m>n+k\). Suppose \(m\ge M\)
and set \(B=2^k-k\), \(T(v)=v(v-1)^{k-1}\).
By Lemma~\ref{lem:gap} and monotonicity of \(\wt\),
\[
 B2^{m-B}\le n2^{m-n}\le T(m).
\]
We claim \(T(M)< B2^{M-B}\). For \(k=2,3\) this reads
\(30<32\) and \(2366<2560\).
For \(k\ge4\) we have \(k^2\le2^k\) by induction, so \(B\ge4\)
and \(k(k+1)\le M-B+2\). Hence
\(T(M)<2^{k(k+1)}\le B2^{M-B}\).

For \(v\ge M\ge2k\), Bernoulli's inequality yields
\[
 \frac{T(v+1)}{T(v)}
   =\frac{1+1/v}{(1-1/v)^{k-1}}
   \le\frac{v+1}{v-k+1}\le2.
\]
Thus \(T(m)<B2^{m-B}\), a contradiction. Equation~\eqref{eq:consec}
gives attainment and uniqueness.
\end{proof}

In particular \(2^{m-n}\le m^k<2^{k(k+1)}\) when \(m\ge4\),
so any violation of the linear bound has \(n<k(k-1)\).

\subsection{Least parameters of a violation}

A public comment \cite{sclast} gives a violation with \(n=2,\ k=191\)
and reports \(392\) as the least endpoint by enumeration.
To minimize \(k\) over all endpoints we first prove a separate cutoff.
The start need not be large in general. The example at \(n=2\)
also works at \(n=1\), since the two weights are equal and
lowering \(n\) preserves the violation.

\begin{theorem}\label{th:least}
Every solution with \(m>2(n+k)\) has \(k\ge177\) and \(m\ge392\).
Both bounds are attained together. At \(k=177\) a violation requires
\(n=18,\ m=392\).
\end{theorem}
\begin{proof}
Proposition~\ref{prop:bad} gives attainment. For a violation with
\(k\le177\) put \(h=m-n-k\). Then \(m<2h\), so
Lemma~\ref{lem:product} gives
\[
 2^{h+k}=2^{m-n}\le m^k<(2h)^k,\qquad 2^h<h^{177}.
\]
But \(2048^{177}=2^{1947}<2^{2048}\), and for \(h\ge2048\)
Bernoulli's inequality gives
\((1+1/h)^{177}\le h/(h-177)<2\).
Consequently \(m<4096\). This handles every potential violation
of the length bound and every case of equality. Independently,
a violation with \(m<392\)
necessarily has \(k\le194\). It therefore suffices to check
\(1\le m\le4096,\ k\le194\).

Here is the complete finite test. The state \((j,x,c)\) records the
scaled weight \(x\) of the \(c\) selected terms strictly after \(j\).
Start at \((m,0,0)\), and terminate a branch at \(j=0\).
At every other state do the following.
\begin{enumerate}
\item If \(x=j,\ c\ge2,\ m>2(j+c)\), require \(c\ge177,\ m\ge392\),
and, when \(c=177\), also \(j=18,\ m=392\).
\item If \(c>0\) and \(x\) is even, visit \((j-1,x/2,c)\).
\item If \(c<194\) and \(x+j\) is even, visit
\((j-1,(x+j)/2,c+1)\).
\end{enumerate}
Both visits are made when both conditions hold. Testing a state
does not interrupt the descent. Since the first step must include
\(m\), every path uses the prescribed endpoint. For any solution
put \(A=\{a_i:a_i\le j\}\) at row \(j\ge n\). Its invariant is
\[
  \sum_{i\in A} i2^{j-i}+x=n2^{j-n},\qquad |A|+c=k.
\]
It implies integrality of \(x\) and exactly the listed predecessor
rules according as \(j\) is omitted or taken. At \(j=n\) it gives
\(x=n,\ c=k\). Conversely, summing backwards from any recorded
state recovers the identity. Thus the finite test covers all cases.
All requirements in step~1 pass. The exhaustive test and its
sufficiency are checked in Lean as described in
Section~\ref{sec:verify}.
\end{proof}

\section{Formal verification}\label{sec:verify}

The distinction between two quantifiers is important for
Theorem~\ref{th:sim}. The construction chooses the starts after
the length is given. The rigidity threshold is uniform in the
start and depends only on the omission count. The strengthened
conclusion in the introduction combines the two certificates by
taking a finite maximum.

Xu's earlier Lean development \cite{xu} proves a bound on \(n\),
uniqueness at its maximum and existence for all starts through
\(10^4\), among other results. The certificates here use separate
definitions and do not import that development.

The Lean proofs use rational weights and lists of positive, strictly
increasing indices. The definition of \(N(k)\) uses the cardinality
of a set of pairs \((n,\text{list})\). Its finiteness is proved
separately. Table~\ref{tab:lean} gives the principal declarations.
The quantitative refinements in Propositions~\ref{prop:quantgreedy}
and~\ref{prop:distinct} are written proofs outside the scope of the Lean certificates.

\begin{table}[ht]
\caption{Scope of the formal verification.}\label{tab:lean}
\centering\small
\begin{tabular}{ll}
\toprule
Lean declaration&Content\\
\midrule
\texttt{TUZ33.finiteCounts}&Finiteness at each \(k\)\\
\texttt{TUZ33.omission\_iff}&Identity \eqref{eq:mask} in both directions\\
\texttt{TUZ33.simultaneous}&Prescribed counts on a subprogression\\
\texttt{TUZGreedy.greedySimultaneous}&Theorem~\ref{th:sim} with greedy selection\\
\texttt{TUZ33.conjecture33}&The infinite upper limit of \(N(k)\)\\
\texttt{TUZ34.answer}&The implication in Question~3.4\\
\texttt{TUZCount.bijection}&Proposition~\ref{prop:count}\\
\texttt{TUZRigidity.exceptionBound}&Inequality \eqref{eq:cutoff}\\
\texttt{TUZRigidity.eventualGreedy}&Eventual greedy selection at fixed \(s\)\\
\texttt{TUZShortest.eventual}&Last-term replacement and unique minimum\\
\texttt{TUZShortest.frequency}&Positive lower frequency in every progression\\
\texttt{TUZ37.witness3}, \texttt{TUZ37.witness18}&The two supports in Proposition~\ref{prop:bad}\\
\texttt{TUZ37.refutation}&Negation of the universal Conjecture~3.7\\
\texttt{TUZSize.product\_bound}&Lemma~\ref{lem:product}\\
\texttt{TUZSize.sharpBound}&Endpoint bound and equality iff \(m=n+k\)\\
\texttt{TUZSize.attained}&Existence at the maximum for every \(k\ge2\)\\
\texttt{TUZMinimum.minimum}&Theorem~\ref{th:least}, including the finite test\\
\bottomrule
\end{tabular}
\end{table}

The witnesses in Proposition~\ref{prop:bad} are explicit lists
in the formal proof. For Theorem~\ref{th:least},
\texttt{TUZMinimum.cutoff} proves the restriction \(m<4096\) for
violations with \(k\le177\). The declaration
\texttt{TUZMinimum.scanned} checks the finite test by kernel reduction
in \(128\) blocks of \(32\) consecutive endpoints. A separate proof
shows that every relevant solution is tested. The conclusion at
\(k=177\) specifies \(n\) and \(m\). It does not assert uniqueness
of the full list of terms.

Lean~4.33.1 checked the 40 local modules in nine packages, and
\texttt{leanchecker} replayed all 40. The verification script checked the
hashes of the fixed statements, ran 34 type comparisons and audited
the axioms of every local declaration. It permitted only propositional
extensionality, classical choice and quotient soundness. We trust the imported
libraries, including Mathlib. The Lean sources
are not included in this preprint.

\section{Further questions}
For \(s\ge2\), does \(C_s\) have a finite mean or a limiting law
without a restriction on the positions? For the endpoint, does
\(m\le2(n+k)\) hold for every greedy representation? Are there
infinitely many violations among arbitrary supports?

\newpage
\subsection*{Declarations}
\textit{Funding.} This research received no specific grant from any
funding agency in the public, commercial or non-profit sectors.

\textit{Competing interests.} The author declares no competing interests.

\textit{Data and code availability.} This work uses no external dataset.
The Lean proofs and verification scripts are in a private repository.
The Lean sources are not included in this preprint.

\textit{Author contributions.} Ivan Reznikov selected the problem,
set the research priorities and proposed new approaches for the AI
agents to investigate. He directed the agents, critically reviewed
the mathematical arguments, checked the cited sources and decided
which claims to include. He takes responsibility for the manuscript.

\subsection*{Declaration of generative AI and AI-assisted technologies
in the manuscript preparation process}
OpenAI Codex with GPT-6 and additional model sessions developed
mathematical arguments, performed computations, searched the
literature, selected and interpreted references, and reviewed the
arguments and code. AI systems drafted and edited the abstract,
all sections, tables and bibliography. Some of this work was autonomous.

The agents wrote Lean proofs for this project using Mathlib.
They ran Lean to check the formal proofs and
\texttt{leanchecker} to replay the local modules.
The author delegated the formalization and its verification entirely
to AI agents and did not personally review the Lean source code.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}